\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\X}{B_{c_0}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\clD}{\overline{\D}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\title[The corona problem on the infinite polydisk]{Two inner functions and the corona problem\\ on the infinite polydisk}
\author{Jiawei Sun}
\date{December 2026}
\thanks{\textit{AI disclosure.} This manuscript, including its mathematical arguments and exposition, was generated primarily using ChatGPT (OpenAI). No part of the manuscript has been independently checked and understood by a human.}
\begin{document}
\begin{abstract}
Two inner functions on the infinite polydisk satisfy the corona lower bound on the open unit ball of the space of null sequences and generate a proper ideal. A sum over a permutation orbit gives the proof and a dimension-dependent lower bound for symmetric polynomial data. We also construct a family of inner functions with full joint spectrum.
\end{abstract}
\maketitle
\thispagestyle{plain}
\raggedbottom
\setlength{\parskip}{2pt}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\section{A test on the coordinate hyperplanes}
On each polydisk we use the Hardy norm given by normalized Haar measure on the distinguished boundary. Inner products are linear in the first argument. Put
\[
 b_t(w)=\frac{t+w}{1+tw}\quad(-1<t<1),\qquad
 P_d(z)=\prod_{j=1}^d z_j,\qquad U_d(z)=\prod_{j=1}^d b_a(z_j),
 \qquad 0<a<c<1.
\]
For positive parameter the modulus on each concentric circle is maximal on the positive real axis. For two numbers in the real unit interval,
\[
 b_a(xy)-b_a(x)b_a(y)=
 \frac{a(1-a)(1-x)(1-y)(1-xy)}{(1+axy)(1+ax)(1+ay)}\ge0 .
\]
Consequently, on the closed polydisk,
\begin{equation}
 |U_d|\le b_a(|P_d|)\le a+|P_d|,\qquad |P_d|+|c-U_d|\ge c-a .
\end{equation}

\begin{lemma}
Suppose that the following restrictions hold.
\[
 g\in H^2(\D^d),\quad 0<s\le1,\qquad
 g|_{z_i=0}=(c-sa V_i)^{-1},\qquad
 V_i=\prod_{j\ne i} b_a(z_j)\quad(1\le i\le d).
\]
Then, for every positive integer,
\begin{equation}
 \norm{g}_2\ge
 \frac{\sqrt d\,(sa/c)^n}{c\sqrt{1+(d-1)a^{2n}}}\qquad(n\ge1).
\end{equation}
\end{lemma}

\begin{proof}
Since $V_i$ is independent of $z_i$, we integrate first in that variable. Thus
\[
 T_n=\sum_{i=1}^d V_i^n,\qquad
 \ip g{V_i^n}=\ip{(c-sa V_i)^{-1}}{V_i^n}
 =\frac1c\sum_{k\ge0}(sa/c)^k a^{(d-1)|k-n|}
 \ge \frac1c(sa/c)^n.
\]
The series converges uniformly. Its coefficients in the inner product are nonnegative since
\[
 \ip{V_i^k}{V_i^n}=V_i(0)^{|k-n|}=a^{(d-1)|k-n|}.
\]
Cancelling the common factors on the torus gives
\[
 \ip{V_i^n}{V_j^n}=a^{2n}\quad(i\ne j),\qquad
 \norm{T_n}_2^2=d\big(1+(d-1)a^{2n}\big).
\]
Summation and Cauchy--Schwarz give (2).
\end{proof}

\newpage
\section{Symmetric polynomial data}
The lower bound applies to all bounded analytic solutions, including nonsymmetric ones.
\begin{theorem}
In each of the indicated dimensions there are two symmetric polynomials satisfying
\[
 \begin{gathered}
 d=16^N,\qquad N\ge1,\\
 \tfrac1{32}\le\max(|f_1(z)|,|f_2(z)|)\le
 \big(|f_1(z)|^2+|f_2(z)|^2\big)^{1/2}\le1\quad(z\in\D^d).
 \end{gathered}
\]
Any bounded holomorphic solution then satisfies
\[
 f_1 h+f_2 g=1\qquad\Longrightarrow\qquad
 \norm{g}_\infty\ge d^{1/4}.
\]
\end{theorem}
\begin{proof}
First consider the rational data with the following parameters.
\[
 a=\tfrac14,\qquad c=\tfrac12,\qquad P_d h+(c-U_d)g=1 .
\]
Restriction to each coordinate hyperplane gives exactly the hypothesis of the lemma with scalar multiplier one. The choice of test power is
\begin{equation}
  n=N,\qquad \norm{g}_\infty\ge\norm{g}_2
 \ge\frac{2\sqrt d\,2^{-N}}{\sqrt{1+(d-1)16^{-N}}}
 \ge\sqrt2\,d^{1/4}.
\end{equation}
For the polynomial version, truncate the same Taylor series in every variable. Put
\[
 L=4N+4,\qquad b_{a,L}(w)=a+(1-a^2)\sum_{k=1}^{L}(-a)^{k-1}w^k,
 \qquad W_d=\prod_{j=1}^d b_{a,L}(z_j).
\]
The geometric tail bound and telescoping the product give
\[
 e_L=(1+a)a^L,\qquad
 \norm{U_d-W_d}_\infty\le de_L(1+e_L)^{d-1}<1/(100d).
\]
It follows from (1) that the polynomials
\[
 f_1=P_d/2,\qquad f_2=(c-W_d)/2
\]
satisfy the required bounds. If the second component of a solution violated the asserted lower bound, then
\[
 P_d(h/2)+(c-U_d)(g/2)=1+(W_d-U_d)g/2 .
\]
The right side differs from one by less than one half in supremum norm. Division by it gives a solution contradicting (3).
\end{proof}

The polynomial pairs are solvable in each fixed dimension, since they have no common zero on the closed polydisk and the characters of the polydisk algebra are point evaluations there. The estimate thus rules out a dimension-independent bound.

\medskip
\noindent\textit{Dependence on dimension.}
More generally, using the rational data in (1), the lemma gives
\[
 n=\left\lfloor\frac{\log d}{2\log(1/a)}\right\rfloor,\qquad
 \norm g_2\ge C(a,c)d^\beta,\qquad
 \beta=\frac{\log(1/c)}{2\log(1/a)}\quad(d\ \text{large}).
\]
Indeed, the floor in the choice of the test power gives
\[
 1\le d a^{2n}<a^{-2},\qquad \sqrt d\,(a/c)^n\ge d^\beta.
\]
With $c=1/2$ fixed, every positive exponent below one half occurs as $a$ varies between $0$ and $c$. For this choice of $c$, dividing both functions by two makes the row norm at most one. Thus the exponent of the dimension in the square-root estimate of Treil and Wick \cite[Theorem 0.2, (0.4)]{TW} cannot be replaced by a smaller exponent valid for every positive corona bound, even with two generators and constant right side.

\newpage
\section{Two inner functions on the infinite polydisk}
Let
\[
 X=\X=\{z\in c_0:\norm z_\infty<1\},\qquad A=H^\infty(X).
\]
Maurizi and Queff\'elec asked whether a lower bound on this whole ball for the sum of the moduli of two Bohr transforms suffices for a B\'ezout identity \cite[preprint, p.~6, after (1.8)]{MQ}. Their half-plane example has a common zero in the ball. Brudnyi and Sasane \cite[\S 2.8(3)]{BS} discuss the related density problem for point evaluations on algebras of invariant Dirichlet series. The following pair gives a negative answer to the question of Maurizi and Queff\'elec.

\begin{theorem}
Set
\[
 a=\tfrac14,\qquad c=\tfrac12,\qquad r_j=1-2^{-j-3},\qquad
 P(z)=\prod_{j\ge1} b_{r_j}(z_j),\qquad U(z)=\prod_{j\ge1}b_a(b_{r_j}(z_j)).
\]
The following pair consists of inner functions and generates a proper ideal of the algebra of bounded holomorphic functions on the ball.
\[
 F_1=P,\quad F_2=b_{-c}(U),\qquad
 |F_1(z)|+|F_2(z)|\ge\tfrac16\quad(z\in X).
\]
The pair also generates a proper ideal in the analytic algebra on the infinite torus.
\end{theorem}
\begin{proof}
Both products converge uniformly on every smaller concentric ball, since
\[
 b_a\circ b_r=b_{b_a(r)},\qquad b_a(r)\ge r,\qquad
 |1-b_r(w)|\le(1-r)\frac{1+|w|}{1-|w|}\qquad(0<r<1).
\]
In particular they define bounded holomorphic functions. On the infinite torus the partial products are unimodular. In either sequence the inner product of two partial products is the product of the intervening factors evaluated at zero. This tends to one, so the limits exist in mean square and are unimodular almost everywhere. Their analytic restrictions to finite coordinate slices are the stated products, by integration in the remaining coordinates. Composition with a disk automorphism preserves innerness.

By (1) and passage to the limit,
\[
 |P|+|c-U|\ge c-a=\tfrac14,\qquad
 |P|+|b_{-c}(U)|\ge \frac{c-a}{1+c}=\tfrac16 .
\]
A solution for the inner pair would give bounded holomorphic functions satisfying
\[
 Ph+(c-U)g=1,\qquad\text{since}\qquad b_{-c}(U)=-\frac{c-U}{1-cU}.
\]
Set the tail coordinates to zero and apply the inverse disk automorphism in each of the remaining coordinates. The restricted equation becomes
\[
 A_dP_d h_d+(c-B_dU_d)g_d=1,\qquad
 A_d=\prod_{j>d} r_j,\qquad
 B_d=\prod_{j>d} b_a(r_j)\ge1-\sum_{j>d}(1-r_j)\ge\tfrac78 .
\]
These substitutions do not increase supremum norms. The lemma, now with the tail factor as scalar multiplier, yields
\[
 \norm g_\infty\ge\norm{g_d}_2\ge
 \frac{\sqrt d\,(aB_d/c)^N}{c\sqrt{1+(d-1)a^{2N}}}
 \ge\sqrt2\,(7/4)^N,\qquad d=16^N .
\]
This is impossible. For a solution on the torus, integration in the tail variables gives the same restricted equation. This operation is multiplicative on bounded analytic functions since all Fourier frequencies have nonnegative coordinates.
\end{proof}

\newpage
\section{The joint spectrum of the products}
An adjoint multiplier argument gives more information on the maximal ideal space. Retain the sequence of radii from Theorem 3 and write
\[
 R_t(z)=\prod_{j\ge1}b_t(b_{r_j}(z_j)),\qquad 0\le t<1 .
\]
For a unital commutative Banach algebra we write its character space as
\[
 M(A)=\{\chi:A\longrightarrow\C:\chi\text{ is a nonzero multiplicative linear functional}\}.
\]
\begin{theorem}
The products have full joint spectrum.
\[
 \big\{(\chi(R_t))_{0\le t<1}:\chi\in M(A)\big\}
     =\clD^{[0,1)} .
\]
\end{theorem}
\begin{proof}
By compactness, it suffices to prescribe values in the open disk at finitely many distinct parameters. Fix these parameters and values, and set
\[
 t_1,\ldots,t_m\in[0,1),\qquad \lambda=(\lambda_1,\ldots,\lambda_m)\in\D^m,
 \qquad u_{i,d}(z)=\prod_{j=1}^d b_{t_i}(z_j).
\]
If no character realizes the prescribed values, the corresponding differences generate the unit ideal by the maximal ideal theorem. Restrict a B\'ezout identity as in Theorem 3 to obtain
\begin{equation}
 \sum_{i=1}^m (s_{i,d}u_{i,d}-\lambda_i)g_{i,d}=1,\quad
 s_{i,d}=\prod_{j>d}b_{t_i}(r_j)\longrightarrow1,\quad
 \sup_{i,d}\norm{g_{i,d}}_\infty<\infty .
\end{equation}
On the Hilbert Hardy space of the finite polydisk, let the multiplication operators and the test vectors be
\[
 M_i h=u_{i,d}h,\qquad
 v_d=\prod_{i=1}^m(1-\overline{\lambda_i}u_{i,d})^{-1}.
\]
The vectors satisfy
\[
 \norm{v_d}_2\le\prod_i(1-|\lambda_i|)^{-1},\qquad
 v_d(0)=\prod_i(1-\overline{\lambda_i}t_i^d)^{-1}\longrightarrow1 .
\]
Since the multipliers are isometries,
\[
 (M_i^*-\overline{\lambda_i}I)v_d
 = M_i^*\bigg(\prod_{\ell\ne i}(1-\overline{\lambda_\ell}u_{\ell,d})^{-1}\bigg).
\]
Expand the product on the right in geometric series. For any fixed multi-index a term before taking the adjoint, apart from its scalar coefficient, is the tensor power of the one-variable inner function
\[
 q=\prod_{\ell\ne i} b_{t_\ell}^{\,k_\ell}.
\]
The parameters are distinct, so this function does not vanish at the zero of the omitted factor. In one variable, the range of multiplication by that factor consists of the functions vanishing at its zero. Hence
\[
 \norm{M_{b_{t_i}}^*q}_2<1,\qquad
 \norm{M_i^*q^{\otimes d}}_2=\norm{M_{b_{t_i}}^*q}_2^d\longrightarrow0 .
\]
The geometric coefficients are absolutely summable independently of the dimension. Dominated convergence proves that the displayed adjoint differences tend to zero in norm. Pairing (4) with the test vector now gives the contradiction
\[
 1\longleftarrow |v_d(0)|\le
 \sum_i \norm{g_{i,d}}_2
 \norm{(s_{i,d}M_i^*-\overline{\lambda_i}I)v_d}_2\longrightarrow0 .
\]
\end{proof}

\newpage
\section{Consequences}
\subsection*{Fibers over the coordinate values}
A coordinatewise product of disk automorphisms was used in the example preceding Theorem 5.1 of \cite{ACGLM} to study scalar cluster sets. For two functions, the simultaneous values on a fiber can lie outside the closure of their joint range on the ball.

\begin{corollary}
Every fiber over the closed unit ball of the bidual contains a character outside the closure of the point evaluations on the open ball.
\end{corollary}
\begin{proof}
Fix any point of the closed unit ball of the bidual. Choose coordinate rotations so that
\[
 \xi\in\clD^{\N},\qquad \omega\in\T^\N,\qquad \omega_j\xi_j=|\xi_j|.
\]
Compose both products of Theorem 3 with this rotation. For each positive integer fix the first coordinates at the following values and leave the remaining coordinates free.
\[
 z_j=\frac{n}{n+1}\xi_j\qquad(1\le j\le n).
\]
The first factors of the rotated second product satisfy
\[
 D_n=\prod_{j\le n} b_a\left(b_{r_j}\left(\tfrac n{n+1}|\xi_j|\right)\right)
 \ge\prod_{j\le n} r_j\ge\tfrac78 .
\]
Theorem 4 applies to each tail, since its proof only requires the products of the remaining constants to tend to one. Rotations induce algebra automorphisms. Thus one can prescribe zero for the first tail product and the value given below for the second. Composing the resulting character with restriction to the slice gives
\[
 \mu_n=c/D_n\in\D,\qquad
 \chi_n(P(\omega\,\cdot))=0,\qquad
 \chi_n(U(\omega\,\cdot))=c .
\]
Any cluster point has the prescribed coordinate values and hence the prescribed restriction to the continuous linear functionals, by density of finite sums in the dual of the space of null sequences. The gap in Theorem 3 excludes the closure of the point evaluations.
\end{proof}

\subsection*{Dirichlet series}
Under the Bohr correspondence for bounded Dirichlet series \cite{HLS,MQ}, the two products giving the obstruction can be written, with the primes in increasing order, as
\[
 \prod_{j\ge1} b_{r_j}(p_j^{-s}),\qquad
 c-\prod_{j\ge1} b_{b_a(r_j)}(p_j^{-s})\qquad(\Re s>0).
\]
These are bounded and expand absolutely on each closed half-plane strictly inside the right half-plane. Indeed, for an individual factor the sum of the absolute values of its nonconstant Taylor terms at a given radius is
\[
 \frac{(1-r^2)\rho}{1-r\rho}\le\frac{2(1-r)}{1-\rho}\qquad(0\le\rho<1).
\]
On any such half-plane all the radii are bounded by a common constant less than one. A B\'ezout identity of bounded Dirichlet series would lift to the excluded identity on the full ball.

\end{document}